\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cubic conditions and nowhere-zero vectors in dimension twenty-five},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathcal E}
\newcommand{\spn}[1]{\langle #1\rangle}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rk}

\begin{document}

\title[Cubic conditions and nowhere-zero vectors]{Cubic conditions and nowhere-zero vectors in dimension twenty-five}
\author{Nazeeh Abdul-Hadi}
\date{December 21, 2026}

\begin{abstract}
Over the five-element field, every invertible matrix
of order at most twenty-five admits a vector avoiding
one prescribed value at each input and output coordinate.
For the new order the projection argument leads to
a system of nine checks with unusually few repeated
directions. We shorten its kernel to three dimensions.
The coefficient at the product of fourth powers must
vanish as a cubic on an entire space of possible shifts.
In the collinear case five double positions impose ten
simultaneous identities on second derivatives. In the
other case four configurations survive a plane calculation,
and each supplies three short equations. We give exact
finite checks and formalize parts of the proof in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}
The Alon--Jaeger--Tarsi conjecture asks whether every
invertible matrix over a finite field with at least four
elements takes some vector without zero coordinates to
another such vector. We prove the following result.

\begin{theorem}\label{matrix}
For $1\le n\le25$, $A\in\GL_n(\F_5)$ and
$\alpha,\beta\in\F_5^n$ there is $x\in\F_5^n$ with
\[
          x_i\ne\alpha_i,\qquad (Ax)_i\ne\beta_i
                           \quad(1\le i\le n).
\]
\end{theorem}

For nonprime fields the conjecture follows from Alon and
Tarsi \cite{AT}. For prime fields see Nagy and Pach
\cite{NP} and Peng and Wu \cite{PW}. All primes at least
seven are covered by \cite{Seven} and independently by
Wu and Peng \cite{WP}. At five see TCSExam \cite{TCS},
Oli Research \cite{Oli} and SII MathRSI \cite{RSI}.
We use the preceding bounds in
\cite{Small,Supports,Proj,Coll,Fibr,Piv,Res,Inc,Crit}.
The last two give the matrix result through order
twenty-four and avoidance with one additional homogeneous
form through rank twenty, respectively.

The main difficulty in the next order is that the
shorter parity check systems inherited from a projection
need not be among those previously solved. For example,
there can be nine checks on nine single positions and
twelve pairs. The multiplicities say little about which
entries can be prescribed independently. We prove a
polynomial identity using the full space of shifts of a
three-dimensional subcode. Different choices of subcode
impose restrictions on one common space. This step and
the analysis of a second coefficient in the truncated
ring are in Sections~\ref{nine} and~\ref{ten}. The
resulting smaller systems, as well as the six-check
systems arising directly, are handled in
Sections~\ref{smallchecks} and~\ref{six}. The final
integer bounds use only the two support tests and a
short list of restrictions on individual row words.

\section{The reduction to systems of checks}
\subsection{The list and its code}
Suppose there is a first failure of homogeneous avoidance
over $\F_5$ at matrix order twenty-five. The list $M$
of coordinate forms and rows of the invertible matrix
spans a space $V$ of dimension twenty-five. It is the union
of two labelled bases. A functional on $V$ is evaluation
at a column $x$. A \emph{witness}, meaning one nonzero
on every label, would therefore have $x$ and $Ax$ nowhere
zero. Thus $M$ is \emph{blocking}, meaning it has no witness.

Write $\delta(F)=2\dim F-|M(F)|$ for the slack of a
subspace, where $M(F)$ is the list in $F$. Surplus is
the negative of slack. A list of nonzero labels of
nonpositive maximum surplus partitions into two independent
lists by matroid partition \cite{Ed}. Completing to bases,
the order twenty-four theorem \cite{Inc} gives affine
avoidance through that rank. Here affine avoidance allows
one prescribed excluded value per label. To extend a
witness on a subspace, extend arbitrarily and solve the
remaining affine problem on the quotient. To homogenize,
replace a label $v$ with excluded value $\alpha$ by
$v-\alpha z$ and adjoin the new basis vector $z$ as a
label. A witness rescales to value one on $z$.

Use the following homogeneous results from
\cite{Small,Proj,Piv,Res,Crit}.
\begin{enumerate}
\item $\E(20)$ gives avoidance through rank twenty for
maximum surplus at most one. Through rank twenty we
can also allow maximum surplus two, provided equality
is attained only in dimension one or in dimensions three
through fifteen. Indeed solve a smallest subspace
attaining two and extend by affine avoidance, using
\cite[Lemma~3.1]{Proj} and the rank-fifteen exclusion
in \cite[Theorem~1.1]{Crit}. We call this the surplus test.
\item For total surplus three in ranks five through ten,
with proper surplus at most two attaining two only above
dimension two, there is a witness. Otherwise the
recognition lemma \cite[Lemma~9.1]{Small} gives nonpositive
proper surplus, excluded by \cite{Small,Res,Crit}.
\end{enumerate}
These tests also work in a larger specified ambient space
within the given rank range, checking bounds on all its
subspaces.

Let $d_i$ be the smallest support size of an $i$-dimensional
subspace of the evaluation code of $M$, the code of all
words $(f(v))_{v\in M}$ for linear functionals $f$. Call
a two-dimensional subcode a pencil. The girth is the
minimum support size of a nonzero relation.

\begin{lemma}\label{slack}
The girth is at least five, $d_1\ge8$ and $d_2\ge12$.
Proper slack is at least three from dimension three on,
and at least four in dimension seven and from dimension
eleven on.
\end{lemma}
\begin{proof}
Use the proof of \cite[Lemma~2.1]{Inc}, based on
\cite[Sections~2 and~3]{Fibr} and \cite[Lemma~4.1]{Piv}.
We record the changed ranks to check the inputs.
The smaller matrix orders suffice for the initial slack
and girth and the first distance bound. Contracting eight
labels in rank five to two axes leaves rank twenty-two
with nonpositive maximum surplus. For the other spaces of
slack two in dimension $r\ge3$, the single-axis contraction
has rank $26-r\le20$ with maximum surplus one.
The weight-six contraction has rank twenty-three and
nonpositive maximum surplus. At weight seven the rank
is twenty-two, total surplus zero and proper surplus at
most one. Equality requires rank at most twenty, since
equality in rank twenty-one would lift to a hyperplane
of slack at most three, contrary to distance six.

The two-axis contraction for slack three in rank seven
has rank twenty with maximum surplus one. For slack three
in rank $r\ge11$, the Griesmer bound with distance eight
on $2k+3$ positions in dimension $k=25-r$ gives $k\ge5$.
Thus $r\le20$ and the single-axis argument uses $\E(20)$
locally and the surplus test in rank $k+1\le15$.

For a pencil the common kernel now has rank twenty-three.
At support ten the two merger tests give forty-one labels
in rank twenty-two or forty in rank twenty-one. At support
eleven they give forty in rank twenty-one or thirty-nine
in rank twenty or twenty-one. The total surplus is
nonpositive. In rank twenty-two the proper surplus is
nonpositive after simplifying lines. Otherwise proper
surplus one uses only ranks through twenty. Proper surplus
two from rank sixteen on is impossible by slack four at
high rank, as in \cite[Lemma~4.1]{Piv}. Thus the same
surplus tests and exceptional plane argument apply to the
nine patterns of \cite[Section~3]{Fibr}.
\end{proof}

\subsection{The projection bound}
For a subspace $U$ let $a=\dim U$, $k=25-a$, and call
the labels in $U$ marks. Group the other labels by
projective direction modulo $U$. Write $k+c$ for the number
of groups, $p_i$ for their sizes and $w=\sum p_i$.
By the root lemma of Wu and Peng \cite{WP} there is a
space $U$ spanned by labels and integers $q,h$ such that
\begin{equation}\label{WP}
 0\le h\le q,\quad 1\le a\le1+2q+h,\quad
 k+c\le45-5q-h,\quad w\le25+k-h .
\end{equation}
Indeed the full product of the labels vanishes in
$\operatorname{Sym}(V)/(v^5:v\in V)$, since otherwise a
surviving top monomial also survives reduction by
$X_i^5=X_i$. Apply the lemma to a minimal vanishing
subproduct and restore omitted labels as in
\cite[Section~1]{Inc}. Simplicity follows from girth.
The space is proper since $5+5q+h\ge2a+3$.
We obtain $c\le21-3q$, hence $q\le7$ and $k\ge3$.

Normalize the labels in each group to a common image.
Choose a local witness on $U$ and extend it arbitrarily.
The possible corrections killing $U$, evaluated once on
each group, form a linear code of rank $k$. Take a full
rank $c$-row parity check matrix $H$ of this code.
We must solve $Hy=0$ with at most $p_i$ values forbidden
on coordinate $i$. Later, after fixing some coordinates
or translating lists, the right hand side can be any
target. A group of size one, two or three is a unit,
double or triple, respectively.

Any dependency among columns of $H$ has weight at least
eight and two independent ones have union of weight at
least twelve, using the actual sizes $p_i$. Indeed one
gets an evaluation word by repetition in each group
and insertion of zeros on $U$. Also the row space of $H$
has minimum distance at least three, as its words are
relations on distinct nonzero projected directions.
With weights in increasing order the necessary tests are
\begin{equation}\label{prefix}
  \sum_{i\le c+1}p_i\ge8,\quad
  \sum_{i\le c+2}p_i\ge12,\quad
  \sum_{i\le c-2}p_i+p_{c+4}+p_{c+5}\ge8,
\end{equation}
the last when $c\ge2$ and $k\ge5$. For that test project
the checks modulo the first $c-2$ columns. If these are
independent two of the next seven have dependent images,
and otherwise the assertion is immediate.

\subsection{Identifications}
Identify two labels within a group by killing their
difference on $U$. This saves an exclusion. The support
bounds still use their original weights.
\begin{lemma}\label{mergers}
A local witness can identify any one specified pair,
or all of any three specified labels within one group.
For $a\le16$, among any six doubles one can identify
the members of two of them, and among ten doubles the
members of three.
\end{lemma}
\begin{proof}
A single difference is nonzero and its span is unmarked
by girth. For three labels the two differences from
one are independent with unmarked span by girth. In the
quotient by this span or the one difference, local
surplus is at most one by slack three and girth. The
rank is at most twenty when two dimensions are
contracted. For one difference with $a=22$, use
nonpositive maximum surplus by slack three and girth
and apply affine avoidance.
For two identifications use the unmarked joining line
argument of \cite[Lemma~4.2]{Fibr}, valid also for six
differences taken from a fixed member in each group.

For three use \cite[Lemma~2.2]{Inc}. In that proof
the exclusion in ranks five and six with three pairs
now uses an affine rank $l\le20$. When proper surplus
is nonpositive and total surplus at most one, homogenizing
can give rank twenty-one with nonpositive total surplus.
Solve a proper subspace of surplus one by $\E(20)$ and
extend, or use affine avoidance if none occurs. The
other branches there, splitting first or fixing the third
double, homogenize in rank at most twenty.
Thus the unmarked triple argument of
\cite[Lemma~5.2]{Piv} applies with the same six finite
checks. Its local quotient has rank at most thirteen
for an independent triple. Slack four in high rank still
restricts surplus three to dimensions at most seven, and
the cited exclusion in ranks five and six prevents even
surplus two in dimensions two and three. The same
surplus tests apply.
\end{proof}

\begin{lemma}\label{small}
The projection in \eqref{WP} has $q\ge3$.
\end{lemma}
\begin{proof}
Apply \cite[Lemmas~4.3 and~4.4]{Piv} as in
\cite[Section~2]{Inc}. At rank at most two girth precludes
any merger. For $q=1$ we have $a=3+h$ and slack three,
with at least $7-h$ differences from fixed members in
their groups. Two identifications leave at most one
total surplus in the affine correction problem, with
nonpositive proper surplus. At positive surplus after
simplification, at least $5-h$ doubles remain. Solve
on enough to reach rank nineteen and homogenize for
$\E(20)$.

At $q=2$ the number of directions is at most $k+15$.
The affine auxiliary problem of nonpositive proper surplus
in \cite[Lemma~4.3]{Piv} can now use ranks four through
twenty-four, at most fifteen directions above rank and
total surplus $b\le3$, with rank at least fourteen if
$b=3$. Indeed at positive surplus there are at least
$k+b-15$ doubles. Solve successively on doubles to
reach rank at most fourteen. At surplus three at least
one double remains, and homogenization uses the surplus
test through rank fifteen.

Here $3\le a\le7$, $\delta(U)\le5$ and there are at
least $18+h-2a\ge6$ differences. After two identifications
the total surplus is at most three and proper surplus
at most two. A maximizing proper subspace of positive
surplus has dimension at most eighteen, since its
preimage has slack at most four and codimension at
least four by Griesmer. At surplus two the dimension
is at most seven by high-rank slack four. Thus the
homogenization and maximality argument of the cited
proof remains in range. In its exceptional plane case
the preimage has slack three, dimension at most nine
and at least six differences, with the direction count
dropping by at least six. The slack-three case just
uses two identifications and the same affine auxiliary
problem. This excludes $q=2$.
\end{proof}

\section{A span with two extra directions}
\begin{proposition}\label{threeq}
No successful projection has $q=3$.
\end{proposition}
\begin{proof}
Here $k\ge18-h\ge15$, $a\le7+h$, $c\le12$,
and $\delta=\delta(U)\le7$. As in
\cite[Proposition~3.1]{Inc}, in any further quotient of
rank $l\ge2$ with at most $2l+7$ labels there must be
at least $l+10$ directions. Otherwise the first eleven
or fewer weights have to sum to twelve or more by the
pencil bound, requiring at least $12+2(l-2)$ labels.
Consequently $10\le c\le12$. In the first quotient any space
of dimension $j\le k-2$ carrying at least $2j$ labels
contains at most $j+c-10$ directions.

Let $s,t,g$ count units, doubles and larger groups. Put
$e$ equal to the total excess over two of the larger
groups and $b=\delta-e$. Counting gives
\[
    s=2c-b,\qquad d=t+g=k-c+b\le k-3.
\]
The preimage of the span of the $d$ nonsingletons has
slack at most $b$, so $b\ge3$. Their span has rank at
least $d-2$ by the direction bound. Its preimage therefore
has dimension at least $25-c+b-2\ge14$, giving
\[
       4\le b\le7,\qquad g\le e\le7-b,\qquad
       t\ge 2b-4.
\]

Identify the members of $j=b-4$ doubles by a local
witness. This uses ten doubles for three identifications,
at least eight for two, or a single difference for one.
For $b=4$, if there is a group of size five identify
one pair there instead. Every group now has a nonempty
allowed list. Treat the $j$ identified doubles as units.
Let $D$ consist of the $d-j$ other nonsingletons. Its span
has rank $d-j-\mu$ and contains $\eta$ units, including
any among the $j$. Then $\mu+\eta\le2$ by the direction
bound. The preimage has rank $25-c+4-\mu\ge15$ and
slack at most $b-2\mu-\eta$. Hence
\[
              2\mu+\eta\le b-4 .
\]
In particular $\mu\le1$.

We first suppose $\mu+\eta>0$. Solve on $D$ and the
$\eta$ units in its span. At $\mu=0$ choose entries
independently on $D$. Every included unit depends on
at least two of them, by distinctness of directions.
At $\eta=1$ we have $e\le2$ so there is a choice avoiding
its exclusion. At $\eta=2$ we have $e\le1$, so each
included unit depends on at least one double having
three or more choices. Uniform choices give a probability
at most $1/3$ for each failure.

At $\mu=1$ there is one equation on $D$, involving at
least three entries. Since $e\le1$, Cauchy--Davenport
solves the equation. If also $\eta=1$ then $e=0$.
Shrink all lists on $D$ to size three. The permitted
solutions span the equation's hyperplane affinely.
Indeed, hold all but three participating positions
fixed, arbitrarily within their lists. There are at
least four solutions on the three. Each value in the
third list has a representation by the first two,
and at most two totals have just one representation.
For the latter assertion there are nine representations
in all, each total has at most three, and at most one
total can have three, as a three-set is fixed by no
nonzero translation. A line meets the grid in at most
three points. Thus these solutions span the plane on
the three positions, and the remaining positions can
range over a whole product of lists. This proves the
affine spanning assertion, so the additional unit can
be kept off its forbidden value.

If $\mu=\eta=0$, reserve a double in $D$ and solve on
the rest. No reserved direction lies in the solved span.
Keep two distinct exclusions on this double, adding
one if necessary. In either case pass to the residual
affine problem after extending the assignments arbitrarily.
Its rank $l$ and surplus $b'$ are
\[
 (l,b')=\begin{cases}
 (c-4+\mu,4-2\mu-\eta)&\text{if }\mu+\eta>0,\\
 (c-3,4)&\text{otherwise}.
 \end{cases}
\]
Here $6\le l\le9$, counting all exclusions with multiplicity.
The solved directions have used at least twice their rank
plus $e$ original labels.

In a proper hyperplane distance eight gives residual
surplus at most $b+2-8\le1$. For a subspace of dimension
$i$ and codimension at least two take its preimage in
the first quotient. At negative original surplus the
residual surplus is negative. Otherwise there are at most
$i+2$ residual directions there, counting distinct directions
in the first quotient even if they coalesce in the second.
Only one can carry two exclusions. Thus the surplus is
at most $3-i$, at most one for $i\ge2$ and at most two
for $i=1$.

Homogenize with one new label. A subspace containing
that label loses one unit of surplus compared with its
projection. A subspace missing it projects injectively.
After simplifying lines, proper surplus greater than
one can therefore occur only in dimension $l$, over
the full residual space. There it is at most three,
since at $b'=4$ the double loses a label.
Total surplus is at most three as well. For maximum
surplus at most two use the surplus test. Otherwise
apply recognition and the exclusion of three surplus
labels in ranks six through ten on a smallest space
attaining three, then extend by affine avoidance.
\end{proof}

\section{Counting the profiles and solving three checks}
\subsection{Profiles}
The table counts candidates passing the projection and
prefix bounds. It uses unpadded direction counts and
weights, including all unused degrees and omissions.
Here $s,t$ count units and doubles and $e$ counts
labels in excess of two in the larger groups.
\begin{center}
\begin{tabular}{cccc}
\toprule
$q$&$c$&Number&Restrictions\\
\midrule
3&$10,11,12$&$5511,2696,979$&Prop.~\ref{threeq}\\
4&$4,\ldots,9$&$15,20,20,20,20,15$&
  $2c-9+e\le s\le2c-8$\\
5&4&78&$s=0,\ e\le3,\ t\ge10$\\
5&5&120&$s\le2,\ e\le s+1,\ k+c\ge14$\\
5&6&84&$1\le s\le4,\ e\le s-1,\ t\ge16-2s$\\
6&3&4&see below\\
\bottomrule
\end{tabular}
\end{center}
There are no other candidates. We make no realizability claim. In the $c=9$ row there are nine
units and at least twelve doubles, or ten units and
at least ten doubles. In the six-check row only the case
of four units and at least ten doubles can have a group
above size four, and that group has size five.

For the enumeration in \texttt{profiles.py}, take
$3\le q\le7$, $0\le h\le q$, $1\le a\le1+2q+h$
and $k\le d\le45-5q-h$ with $k=25-a$ and $c=d-k$.
Starting with budget $50-a-h$, take $d$ successive
positive integers in nondecreasing order, each at most
the remaining budget divided by the number of positions
yet to fill, including that position. Subtract the
chosen weight from the budget. Discard a branch as
soon as a test of \eqref{prefix} fails and allow any
final unused budget. This gives $9582$ candidate profiles with
$q,h,a$ counted.

\subsection{A coefficient test}\label{coeff}
Suppose $H$ has $c$ rows and columns defining linear
forms $L_j(X)$ in $c$ variables by the dot product.
If the lists of permitted values have sizes greater
than $e_j$, with $\sum e_j=4c$, then it suffices that
\[
             [X_1^4\cdots X_c^4]\prod_j L_j(X)^{e_j}\ne0.
\]
Indeed by multinomial expansion this is the coefficient
of $Y^e$ in $\prod_i (HY)_i^4$ times
$\prod e_j!/(4!)^c$. The factor is nonzero since every
$e_j\le4$. Use the indicator polynomial
$\prod_i(1-((HY)_i-z_i)^4)$ for any desired target $z$
and apply the Combinatorial Nullstellensatz \cite{CN}.
To test the coefficient one can sum the homogeneous
polynomial on projective representatives. The sum is a
nonzero constant multiple of that coefficient, by the
power sums over $\F_5$.

\begin{proposition}\label{q6}
The row $q=6$ is impossible.
\end{proposition}
\begin{proof}
The calculation for three checks has the following counts.
In the last column three members of a single group have
been identified.
\begin{center}
\begin{tabular}{crrr}
\toprule
Weights&Configurations&Direct&After identification\\
\midrule
$222333333$&784&672&112\\
$2223333333$&112&112&0\\
$222333334$&34224&0&34224\\
$223333333$&26040&0&26040\\
\bottomrule
\end{tabular}
\end{center}
All columns are nonzero and projectively distinct
since any two weigh at most seven. The first three
are independent, also by distance. Send them to a
basis and take the rest as distinct points from the
other twenty-eight points of the projective plane,
in increasing index order within each block of equal
weight among these remaining positions. Require three
on a line to weigh at least eight and four on a line
at least twelve. Test all choices in Section~\ref{coeff}
with $0\le e_j\le4-p_j$ and sum twelve, stopping on
success. If necessary increase the upper bound by two
at one position of weight at least three, trying all
such positions until success. This is \texttt{three.cpp}.
The latter test uses Lemma~\ref{mergers}. The position
can be chosen before fixing the local witness since
the coefficient only uses the check matrix.
\end{proof}

\subsection{The earlier check bounds}
For $q=4$ and $4\le c\le8$ use
\cite[Sections~4--7]{Inc}. The cases through six checks
are excluded by the same twelve points in a plane.
Here $k\ge12$ and at most one triple need be omitted.
At seven checks there are five units and at least
fourteen doubles, impossible by projection modulo the
units, or six units and at least twelve doubles.
In the latter case use the six-unit argument of
\cite[Section~8]{Piv}, retaining ten doubles.
At eight checks there are seven units and at least
thirteen doubles, or eight units and at least eleven.
Use the corresponding argument of \cite{Inc} on twelve
or ten doubles, respectively. In each case discarded
lists have size at least two and at least three in
the seven-unit case. In addition to the support
conditions these arguments require choosing a local
witness nonzero on up to three lifts of unit triples.
The lifts of actual three-term relations are nonzero
by girth. The local dimension is at most thirteen,
and slack three permits these extra labels by $\E(20)$,
after simplifying lines.

For $q=5$ at four checks use the nine-column test in
\cite[Proposition~4.1]{Res}, identifying a pair in the
only possible group of size five when needed. At five
checks use the tests of \cite[Section~5]{Inc}. For zero
units there are at least thirteen doubles, for one unit
at least eleven and for two units at least nine.
Thus $F_0,F_1,F_2$ suffice, respectively. The
identifications follow from Lemma~\ref{mergers}, with
$a\le16$. At two units one can again identify a pair
in a group of size five, since $F_2$ needs no other
identification. The short equation in the cited proof
is still solvable by the estimate $6+s-e\ge5$.

\section{Four and five check equations}\label{smallchecks}
We give some tools for the six- and nine-check rows. These
are statements about covering every target. A double
normally has three allowed values, and can have four after
an identification. The word \emph{available} means the
position is an original double at which we may request
this identification. The check matrix specifies a required
single pair or a set of eligible doubles. In the latter
case the merger lemma selects two or three of that set
using the differences and local marks. The list tests
allow every such placement of the identifications. In particular we never choose a second local
witness based on an intermediate affine target.

\subsection{Integer bounds}
The following tests will be proved in Section~\ref{cert}.
The parameters $s,r,t$ count unit columns with four
allowed values, doubles with four and doubles with
three, respectively. The two support tests are required
on the column dependencies, with weights one and two
as indicated. The row space must have minimum support at
least $g$ on this list, with the one exception given below.
The number of independent checks is $c$.
The last column is a lower bound on the number of solutions
for each target after shrinking the lists to the specified sizes.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Test&$c$&$s$&$r$&$t$&$g$&Solutions\\
\midrule
$D$&5&0&3&8&5&8\\
$T$&5&2&2&6&2&10\\
$S_1$&6&1&3&11&6&1053\\
$S_2$&6&2&3&9&5&271\\
$S_3$&6&3&3&7&4&116\\
\bottomrule
\end{tabular}
\end{center}
For $S_3$ a row word using all three units need not meet
the bound on $g$. As always a row word means a linear
combination of the rows, and the minimum concerns nonzero
words only.

\subsection{Three rank-four calculations}
Consider columns $v_i$ of rank four with every three
independent and every five spanning. Write $L_i(X)=v_i^{\mathsf T}X$,
$P=\prod L_i$ and let $\Lambda$ extract the coefficient at
$X_1^4X_2^4X_3^4X_4^4$. The following are finite calculations.
\begin{enumerate}
\item On seven columns define
\[
      Q(b,c)=\Lambda\big(P^2(b^{\mathsf T} X)(c^{\mathsf T}X)\big).
\]
Its rank is at least three.
\item On eight columns, either $\Lambda(P^2)\ne0$ or
some linear form in $b$ given by
$\Lambda((P^2/L_i)(b^{\mathsf T}X))$ is nonzero.
Consequently eight three-element lists suffice after
at most one identification, provided that the available
columns span. Indeed in the second case choose an available
$v_j$ giving nonzero value, and use Section~\ref{coeff}.
\item On nine columns take heights $h_i$, with the first
four heights zero in a normalization with the first
four columns a basis. The linear forms on the remaining
five heights
\[
              \Lambda\left([Z]\prod_{i=1}^9
                      (L_i+h_iZ)^{e_i}\right),
 \qquad \sum e_i=17,\quad 0\le e_i\le2
\]
span the full dual space if we also allow a single
exponent to be three.
\end{enumerate}
Here are the details of \texttt{small.cpp}. Normalize
a basis to the four coordinate points. Take the fifth
point to be $(1,1,1,0)$ or $(1,1,1,1)$ by coordinate
permutations and scalings. This suffices because no three
are collinear. Take the remaining points as an unordered
set among the $156$ projective points, excluding any
third on a line or fifth on a plane. As in
\cite[Section~6]{Piv}, evaluate the coefficients up to
a nonzero factor by summation on the projective points.
For seven columns we compute the rank of
$\sum_y P(y)^2yy^{\mathsf T}$. Among $9360$ configurations
there are $3837$ of rank three and $5523$ of rank four.
On eight columns $47980$ of $175976$ configurations
give zero square coefficient. For all of these some
$\sum_{y:P(y)\ne0}P(y)^2y/L_i(y)$ is nonzero.

At nine columns we can always choose the fifth to have
all coordinates nonzero. Each coordinate plane contains
at most one additional point, and there are five to
choose from. Keep the lexicographically first completion
under permutations of this five-point frame. The action
is given by permuting five coordinates modulo the
all-ones vector. The height calculation is invariant
since the first four heights can always be cleared by
a shear. Indeed this amounts to adding a linear combination
of the four check rows to the heights, and for a degree
seventeen product the added derivative has coefficient
zero at $X_1^4\cdots X_4^4$ in characteristic five.
The rank of the linear forms from exponents bounded
by two is three, four or five in $410,599,4195$ cases
respectively. It reaches five in every case when also
allowing one three. The code sums the first variation
of the product, including points where a factor
vanishes to order one.

\begin{lemma}\label{height}
With five checks, one unit and nine available doubles,
the support tests suffice for every target after at most
one identification if the doubles span the check space.
With two units and eight available doubles, two
identifications suffice under the support tests.
\end{lemma}
\begin{proof}
In the first case put the unit last in a basis of the
check space. Project away that unit. The nine columns
now satisfy the third calculation. Indeed three dependent
images would lift to weight at most seven and five in rank
three to a pencil on at most eleven. Clear the first
four heights as above. The remaining heights cannot
all be zero, so use an exponent vector giving a nonzero
value. Take exponent three on the unit. This gives the
top coefficient for five checks in Section~\ref{coeff}.
In the second case rank below five or a word of support
one in the rows would put at least nine columns including
a unit in rank four. The lightest six would weigh at most
eleven, impossible. Use Lemma~\ref{mergers} for two
identifications and test $T$.
\end{proof}

\begin{lemma}\label{eleven}
Suppose eleven columns in rank five have every three
independent and every five of rank at least four. Suppose
the minimum row support is at least two. Give them lists
of at least three permitted values, with at least ten
available doubles. Then identifications as in
Lemma~\ref{mergers} suffice for every target.
\end{lemma}
\begin{proof}
The two support tests hold with all weights two.
At minimum row support at least five identify three
of the available doubles and use $D$.
Otherwise put a word of least support first by row
operations. For support two or three, its zero columns
include eight as in the second calculation. They span
the hyperplane and their available columns span it too.
Solve the first equation by Cauchy--Davenport, fix any
unused positions and solve on the eight.

At support four the seven zero columns give the first
calculation. Normalize the four outside columns to
$(1,b_j)$, scaling lists accordingly. The differences
$b_i-b_j$ span at least two dimensions by independence
of any three columns. Choose a pair for which this
difference is outside the radical of $Q$, and an
available column $v_l$ among the seven with
$Q(b_i-b_j,v_l)\ne0$. This is possible since the
available columns span the hyperplane. Identify
the members of that double.

The two selected outside positions can give at least
two representations of some sum by counting. Choose
the other two to complete this sum to the first target
by Cauchy--Davenport. The two representations provide
a two-element list in direction $b_i-b_j$ up to translation.
With the seven inside columns use exponents two,
increased to three at $l$, and exponent one for
the additional binary choice. The coefficient is
$Q(b_i-b_j,v_l)$, proving the claim.
\end{proof}

\section{Six checks}\label{six}
\begin{proposition}\label{sixchecks}
The six-check row at $q=5$ is impossible. More precisely,
the indicated list systems admit solutions for arbitrary
targets after suitable identifications. For later use the
same conclusion holds with three units, at least twelve
available doubles and no other positions, even without
assuming minimum row support three. In that version the
rank must still be six and the two support tests hold.
\end{proposition}
\begin{proof}
Throughout, enough available doubles for a requested
identification means that the hypotheses on the local list
in Lemma~\ref{mergers} are satisfied. We are within $a\le16$.

\subsection*{Four units}
For four units and at least ten doubles use the argument
of \cite[Proposition~5.2]{Fibr}. The four unit columns
are independent. Modulo any three of them the other unit
and ten doubles give distinct points in a plane with no
four on a line, by the two support tests. Consequently,
conditional on meeting the first two checks after putting
the units on the last four axes, each remaining check
determines a unit value failing its exclusion with
probability strictly below $1/4$ on the ten three-element
lists. Thus ten doubles suffice. This argument allows us
to identify a pair in a group of size five if needed,
since all other positions besides the four units and ten
doubles can be fixed arbitrarily at permitted values.

Otherwise retain eight doubles and identify two of
them by Lemma~\ref{mergers}. Every discarded list is
nonempty. We need the same conditional estimate for
eight columns with two four-element lists and six
three-element lists. For any one determined position,
project modulo the other three unit columns. The eight
points together with the vertical point $(0,0,1)$
are distinct with no four collinear as before. The
first two coordinates therefore have at most two
points in each of the six projective directions.
Normalize multiplicities as in the table, possible
since any ordered triple of directions can be prescribed
by a projectivity of the projective line.
\begin{center}
\begin{tabular}{crrrr}
\toprule
Pattern&Lifts&Fibres&Least size&Largest fraction\\
\midrule
$222200$&720&$32256000$&445&$110/464$\\
$222110$&560&$25088000$&446&$110/462$\\
$221111$&416&$18636800$&448&$112/468$\\
\bottomrule
\end{tabular}
\end{center}
Here use $(1,0),\ldots,(1,4),(0,1)$ in order.
As in \cite[Section~5]{Fibr}, shear the last coordinate
to make the first heights in the first two groups zero
and scale to make the second height in the first group
one. Try the other heights in $\F_5$, requiring distinct
heights in each group and at most three points on each
line missing the vertical point. For each choice of the
two four-sets, use $\{0,1,2,3\}$ there and $\{0,b,2b\}$,
$b=1,2$, at the six others. Translations only shift the
totals. Starting with the point mass at zero, convolve
with each list times its column. For each of the twenty-five
first-coordinate pairs compare four times the largest of
the five counts with their sum. The table from
\texttt{eight.cpp} gives the required strict inequalities.
The four conditional tests use the same fibre on the
first two rows. Thus some choice succeeds simultaneously.

\subsection*{One to three units}
We have $s=1,2,3$, at least $16-2s$ doubles and excess
$e\le s-1$. For the additional assertion at three units
the minimum row support is at least two. In fact a row
supported on one double leaves three units and four
doubles in rank at most five, contradicting the pencil
bound. For a row on one unit, project its zero columns
modulo the other two units. Twelve doubles then give
distinct points of a projective plane with no four
collinear by the support tests, impossible by
\cite[Lemma~7.1]{Proj}.

First suppose some eight doubles lie in rank four.
Their rank and the conditions of the eight-column
calculation follow from the support bounds. All units
must lie outside this space, since one unit and five
doubles in rank four would violate the pencil bound.
We solve the two quotient checks first. Ignore zero
columns in the quotient.
\begin{itemize}
\item For one unit all lists have size at least three.
Two parallel columns fill their direction, and at least
three columns outside that direction suffice by
Cauchy--Davenport. If there is no parallel pair,
minimum row support three gives at least four directions.
Normalize four to the coordinate points and $(1,1),(1,b)$
with $b\ne0,1$. Exponent two on each works by
Section~\ref{coeff}, since $1-b+b^2\ne0$.
\item For two units, if parallel they fill their direction
and the other check is solvable as before, with at most
one triple. Otherwise take them as the two axes. Each
determined value depends on at least two further
positions by minimum row support three. At least one
of these has a three-element list. Choosing the further
values independently and uniformly, each unit fails
with probability at most $1/3$.
\item Three units span the quotient, since if they
were proportional, three units and
four doubles would lie in rank at most five. If two
are parallel they fill their direction. The other scalar
check involves the remaining unit, which contributes
three to the sum of allowed sizes minus one per position.
At minimum row support three there are at least two
further positions, contributing at least $4-e\ge2$.
At minimum support two in the additional assertion
there is at least one double besides the unit.
Otherwise the three unit columns have distinct directions,
and on the one-dimensional solution set for them
each of three exclusions removes only one value.
\end{itemize}
Here and subsequently any positions not needed for
the computation are fixed at permitted values. Having
solved the two checks, complete on the eight doubles
by the second rank-four calculation.

We may now suppose that no eight doubles lie in rank four.
Retain all units and $T=16-2s$ doubles. Consider a nonzero functional on the
six-dimensional check space giving fewer than $g$ nonzeros
on the retained columns, including the possibility of none. Use the
corresponding bound $g$ of $S_s$ and exempt words on
all three units at $s=3$. If no such functional exists,
the retained columns have full rank. Identify three among
the retained doubles, fix discarded values and apply
$S_s$ to obtain a solution.

Suppose there is such a functional. Put its equation
first by row operations. Write $i,j$ for its numbers
of participating units and retained doubles.
Keep the discarded positions free to help on this
equation. The zero columns may always be used on
the remaining five equations.
\begin{enumerate}
\item For $i=0$, three units are impossible since seven
zero columns including three units in rank five
would violate the pencil bound. At $s=1$ we have
$j\le5$ and can retain nine zero doubles with the unit.
At $s=2$ we have $j\le4$ and retain eight with the two
units. Their rank is five, by the exclusion of eight
doubles in rank four. Solve the first equation on the
full list by Cauchy--Davenport, since its minimum support
is three and $e\le1$. Complete by Lemma~\ref{height}.
\item At $i=1$ with $s=2,3$ we have $j\le3,2$,
respectively. This again leaves one unit and nine doubles
or two units and eight doubles. The first equation
is solvable by Cauchy--Davenport, since the participating
unit has four choices, and the other positions
contribute at least $4-e$ to the sum of list sizes
minus one per position. In the additional assertion
one other double suffices. Use Lemma~\ref{height}.
\item At $i=2$ with $s=3$ we have $j\le1$.
The two units alone solve the first equation after
the other participating positions are fixed. There
remain one unit and at least nine doubles, so apply
Lemma~\ref{height}.
\item At $i=2$ with $s=2$ we have $j\le2$. After fixing
any nonunits in the equation, express one unit in
terms of the other, leaving a parameter with at
least three choices. If needed, count this parameter
as a double along with ten of the remaining doubles
to reach eleven positions.
\item At $i=1$ with $s=1$ we have $j\le4$.
For $j\le3$ solve the equation on the full list,
leaving eleven doubles available. For $j=4$ express
the unit in terms of one participating double after
fixing the other three. Choose those three so that
the forbidden unit value is reached at an excluded
value of the chosen double, shrinking its list to
three if needed. This is possible since the three
other doubles can give any sum. Thus the parameter
retains three choices and counts as a group of
weight three. There are ten other available doubles.
\end{enumerate}

In the last two cases retain the indicated eleven
columns on the remaining five equations. The homogeneous
part of any substitution lifts column dependencies
preserving support weights for both words and pencils.
Thus every three are independent and every five have
rank at least four, since at most one column has weight
three. The retained rank is five and the minimum row
support at least two. Otherwise at least nine original
doubles would lie in rank four. Use Lemma~\ref{eleven}.
A parameter column need never be selected for a local
identification. The sequence of substitutions on the
columns and the choice of an eligible set or
required single pair depend only on the homogeneous matrix.
The actual identifications use Lemma~\ref{mergers}. This proves all cases.
\end{proof}

\section{Restricting to three free coordinates}\label{nine}
Consider $q=4$, $c=9$. Retain all $s=9$ or $10$
units and all $t$ doubles, with $t\ge12$ or $t\ge10$
respectively. Only in the second case can a triple
have been discarded. It has at least two permitted
values. Write the retained check matrix as $H=(A,B)$,
with the units first, and put $r=\rk B$. The two
support tests still apply. The rank of $A$ is at
least $s-1$ by the pencil bound. The rank of $H$ is
nine. Indeed rank at most eight would put the ten
lightest columns, of total weight at most eleven,
in rank eight.

\subsection{Low ranks on doubles}
For any $p$ independent row equations, $1\le p\le5$,
vanishing on at least eight common doubles, the number
$u$ of units involved satisfies
\begin{equation}\label{unitsupport}
                        u\ge s-10+2p.
\end{equation}
Otherwise $11-2p$ common zero units and $p$ common
zero doubles would give a pencil on at most eleven
positions in rank at most $9-p$.

Suppose eight doubles lie in a four-space. Project the
equations modulo their span, omitting the eight positions.
We can solve the quotient equations first. Indeed take
any initial solution and consider the coordinate forms
on the kernel. If a set of $u$ units and $v$ doubles
supports $p$ independent relations and no more, its
coordinate rank is $u+v-p$. By \eqref{unitsupport}
its surplus with weights one and two is
$2p-u\le10-s$. No coordinate form is zero. At
$s=9$ all columns were retained and the original
row space has minimum support three. At $s=10$
use \eqref{unitsupport} for one relation. An omitted
triple, if present, was fixed separately. Thus
homogenization has maximum surplus at most one, and
$\E(20)$ applies since $k\le16$. Complete on the
eight doubles by Section~\ref{smallchecks}.

The same argument works if $r=5$ and $t\ge12$.
Use eleven of the doubles. In the absence of eight
in a four-space, they span the five-space and have
minimum row support at least four within that space.
Project away their span as above and complete by
Lemma~\ref{eleven}. Thus we may assume
\begin{equation}\label{largeB}
 \text{no eight doubles in rank four},\qquad
 r\ge6\ (s=9),\qquad r\ge5\ (s=10).
\end{equation}

\subsection{A necessary cubic identity for nine units}
For now let $s=9$. Define
\[
  W=\{v\in\F_5^9:Av\in\operatorname{im}B\},\qquad K=\ker B .
\]
Then $W$ has dimension $r$, and it is precisely the
projection of $\ker H$ to the unit positions. No unit
coordinate vanishes on $W$, since $H$ has no row word
of weight one. A set of double positions is independent
as coordinate forms on $K$ if and only if its removal
from $B$ leaves the same column span. Take any such
triple $J$. This is possible since $\dim K=t-r\ge3$.

The subcode of $\ker H$ supported on the nine units
and $J$ has dimension three. In fact $A$ and any one
double span the check space by the pencil bound on
the ten columns of weight eleven. Parameterize this
subcode by $X,Y,Z$. Write its unit forms as
\[
          L_i=x_iX+y_iY+z_iZ
\]
and the three double forms as $D_j$. The vectors
$x,y,z$ span a three-space $S$ in $W$ since the three
columns in $B$ are independent. The three $D_j$ are
nonzero and pairwise nonproportional. A zero or a
proportional pair would give a pencil missing at least
four of the fifteen positions, using a second double
as well in the zero case. In the projective plane of
these forms each point has weight at most three
and each line at most seven, counting a zero form
everywhere. These are the pencil and distance tests.

\begin{lemma}\label{cubic}
The following cubic must vanish identically as the shifts
$\nu\in W$ and $\alpha\in\F_5^3$ vary.
\[
  [X^4Y^4Z^4]\prod_{i=1}^9(L_i+\nu_i)
                       \prod_{j\in J}(D_j+\alpha_j)^2
\]
\end{lemma}
\begin{proof}
Use the remaining $t-3$ double entries as free variables $T$.
This is possible since the selected twelve columns span.
Choose a linear lift of $T$ to $\ker H$. Thus the entries
at the twelve positions have the displayed form with shifts
linear in $T$. Take one factor per forbidden value at these
twelve positions, padding each double to two factors. In
the top homogeneous part the displayed coefficient is a
cubic in $T$. If nonzero, a monomial uses exponents at most
two except possibly one three. Identify that one pair
when needed. The variables $X,Y,Z$ can take all five
values, and all the other lists are now larger than the
corresponding exponents. The Combinatorial Nullstellensatz
would give a solution. The choice of a monomial precedes
the choice of local witness.

Translating $X,Y,Z$ preserves the indicated coefficient
in degree at most fifteen. A higher exponent contributing
to a fourth power could only be five through seven, with
binomial coefficient zero in $\F_5$. We may therefore
use every lift. Their shifts fill $W\times\F_5^3$, since
the unselected doubles span $\operatorname{im}B$. The
degree being below five, we have the polynomial identity.
\end{proof}

Use $m=9$ if no unit form on the restriction is zero, and
$m=8$ otherwise. At most one can vanish since a zero
counts at every double point. In the second case cancel
the corresponding nonzero linear form $\nu_i$ in the
cubic and project $W$ off that coordinate. Denote the
resulting space in either case by $W'$, so
$\dim W'\ge r-(9-m)$. Reindex the $m$ unit forms and
put $P(\nu)=\prod_{i=1}^m(L_i+\nu_i)$. Taking coefficients
in the three independent shifts gives on $W'$
\begin{equation}\label{weights9}
 [X^4Y^4Z^4]P(\nu)\prod_{j=1}^3 D_j^{a_j}=0,
              \qquad 0\le a_j\le2 .
\end{equation}

\subsection{Collinear double forms}
For $\rk A=9$ we take $D_j=X,Y,Z$. For $\rk A=8$
the double forms have rank two, since the kernel on
the units has dimension one. Here the three double
forms can be taken as $Y,Z,Y+Z$ up to scalars.
Normalize all double check columns to the same nonzero
image modulo $\operatorname{im} A$. Write $u$ for
a generator of $\ker A$. Fix one normalized column $b_0$
and for each normalized column $b_i$ choose $h_i$
with $Ah_i=b_0-b_i$. Thus $h_i\in W$. For a triple
$i,j,k$ as above choose
\[
     x=u,\qquad y=h_i-h_k,\qquad z=h_j-h_k .
\]
Indeed the three double entries are $Y,Z,-Y-Z$.

For $v\in W$ consider the formal polynomial
\[
                 F(v)=[X^4]\prod_{\ell=1}^9(u_\ell X+v_\ell).
\]
With all three double exponents two in the original
cubic of Lemma~\ref{cubic}, we obtain
\[
  (\partial_y^2-\partial_y\partial_z+\partial_z^2)F=0
\]
for directional derivatives $\partial$. Indeed take
the coefficient at $Y^2 Z^2$ of $(Y+Z)^2 F(v+Yy+Zz)$
and multiply by two. This means the sum of the three
edge values $\partial_{h_a-h_b}^2 F$ on the triple vanishes.

If $\dim K\ge5$, extend the triple to five independent
coordinate forms on $K$. Every triple among them gives
the same identity. On five vertices, edge values over
$\F_5$ summing to zero on every triangle are all zero.
For a fixed pair of vertices, the differences of their edge
values to the other three vertices have pairwise sums zero,
by subtracting triangles. Thus the three differences vanish,
so all edges have one common value which must vanish.
Consequently
\[
            \partial_y^2F=\partial_y\partial_zF
                            =\partial_z^2F=0 .
\]
At $m=9$, all coefficients $[X^4Y^aZ^b]P(\nu)$ with
$a+b=2,3$ vanish identically on $W$. For the third
derivatives differentiate the identities once more.

\subsection{Finite test of the cubic identities}
We use \texttt{cubics.cpp}. All operations
are in $\F_5$. Call the arrangements of $D_j$ the basis
and line cases. Start with the corresponding three
points of weight two in the projective plane, add
$9-m$ zeros and enumerate a multiset of $m$ points.
Use point and line weight bounds three and seven.
Normalize each nonzero point by its first nonzero
entry. Identify multisets under the stabilizer of the
three distinguished points. In the basis case use
permutations and diagonal scalings modulo scalars,
of order $96$. In the line case use
\[
 (d,e,f)\longmapsto (d,M(e,f)^{\mathsf T}+d\,w),
\]
where $w\in\F_5^2$ and $M\in\GL_2(\F_5)$ permutes
the three specified projective directions. This gives
$600$ maps. These normalizations change the bases of
the codes and rescale or permute positions, which
preserves all the conditions used. In particular
the coefficient with all exponents four on the
three-dimensional restriction is invariant under
a change of coordinates up to a nonzero scalar.
This follows on passing to the ring modulo fifth
powers, whose degree-twelve piece is one-dimensional.

Take the points in sorted order. One can prune whenever
a prefix is not lexicographically first in its orbit,
since sorting after appending more images only decreases
the first entries. For $P(\nu)$ write $f_{abc}(\nu)$
for its coefficient at $X^aY^bZ^c$. It is homogeneous
of degree $m-a-b-c$ in $\nu$.
\begin{itemize}
\item In the basis case require $f_{abc}=0$ for
$2\le a,b,c\le4$ by \eqref{weights9}.
\item On a line require $f_{4bc}=0$ for $b+c=4,5$
and $b,c\le4$. Indeed products of $Y,Z,Y+Z$ with
exponents at most two span the binary cubics and
quartics in the respective degrees. For the cubics
use $Y^2 Z,YZ^2$ and the products of the two squares
with $Y+Z$. For the quartics use $Y^2Z^2$, the two
products of $Y^2Z,YZ^2$ with $Y+Z$, and the two
products of $Y^2,Z^2$ with $(Y+Z)^2$.
\end{itemize}
Test first the degree-zero conditions, where $a+b+c=m$.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Double forms&$m$&Normalized&Retained\\
\midrule
Basis&8&120206&93\\
Line&8&10927&0\\
Basis&9&1348132&2240\\
Line&9&146621&685\\
\bottomrule
\end{tabular}
\end{center}
At $m=8$ in the basis case form the symmetric matrix of
the polar form of $f_{222}$. The diagonal is zero and its
$ij$ entry for $i\ne j$ is the coefficient at $X^2Y^2Z^2$
after omitting factors $i,j$. The smallest rank among the
$93$ is four. Since the form vanishes on $W'\times W'$,
we have $\dim W'\le8-4/2=6$, hence $r\le7$.

For $m=9$ compute the linear conditions by omitting
one factor at a time. On a line their rank is at
least two, so $r\le7$. This justifies the strengthened
conditions $f_{4bc}=0$ for $b+c=2,3$, since now
$\dim K\ge5$. In both cases discard linear ranks above
three since $W$ has dimension at least six. Take the
kernel of the linear conditions modulo $S$. The latter lies in
that kernel by translation, also checked directly.
Use a complement by setting the three pivot coordinates
of $S$ to zero. Test the projective points of this
quotient, at representatives $\nu$ in the complement,
against the remaining quadratic and cubic equations.
A representative of any point of $W/S$ has to pass,
as subtracting a vector of $S$ keeps it in $W$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Double forms&Points tested&Maximum passing&At least $31$&Planes\\
\midrule
Basis&11812&31&4&4\\
Line&29465&31&28&0\\
\bottomrule
\end{tabular}
\end{center}
A space $W/S$ needs at least $31$ points since $r\ge6$.
At that count they must span vector dimension three.
This leaves just the four basis cases, all with $r=6$.
Reconstruct $W$ by adjoining the passing representatives
to $S$. The support of $W^\perp$ has size six
in each case. A position is in that support precisely
when its coordinate vector lies outside $W$.

\subsection{Excluding the survivors}
For $m=9$ the three independent equations on the units
alone are exactly those defining $W$. Solve on their
support. The coordinate forms have maximum surplus at
most one by \eqref{unitsupport} applied to subspaces
of these equations, and there is no zero form. Thus
homogenization and $\E(20)$ apply. After fixing these
unit values the remaining checks have rank six, since
exactly three equations are supported there. There
remain three units and at least twelve doubles,
with both support tests inherited. Apply
Proposition~\ref{sixchecks}, using its additional assertion
for three units. All requests for identifications in
that argument can be decided before fixing the values.

It remains to handle $m=8$. We may assume every
independent triple of coordinate forms on $K$ has this
case, since any single triple with $m=9$ would suffice.
Only the basis case is possible. Thus $A$ is invertible
and the three vectors $x,y,z$ of unit values on the
restriction are the negatives of the corresponding
columns of $A^{-1}B$ in the natural parameterization.
Each such triple misses one unit position. Any two
of its columns already miss at most one, by the
pencil bound with those two doubles. Hence triples
sharing two positions miss the same unit. The independent
triples on $K$ are connected by such exchanges, by
basis exchange in the rank-three truncation.
All columns except coloops of $B$ occur in some such
triple. Here a coloop is a column outside the span
of the other columns, equivalently a coordinate
vanishing on $K$.

We obtain a check equation supported on one unit and
coloops. There must be at least two coloops by the
original minimum row support. Since $r\le7$, two
coloops when $r=6$ or three when $r=7$ would put at
least nine doubles in rank at most four. Thus there
are exactly two, and the equation uses both of them.

Solve this equation by choosing the two doubles and
determining the unit. Eight checks remain on eight
units and at least ten doubles. Use the eight-unit
argument of \cite[Section~6]{Inc}. We spell out the
attainability issue for the new target. Select ten of
the remaining doubles. Each of the two doubles in
the first equation has at least two choices even
after fixing the other and insisting on the determined
unit exclusion. Choose their values uniformly on the
permitted pairs, and choose any other discarded values
independently and uniformly on their allowed lists.
Every nonconstant affine equation on the free discarded
entries has probability at most $1/2$, by conditioning
on all but a position with nonzero coefficient.

In particular each triple equation on the eight units
can be lifted by eliminating the removed unit coefficient
with the first equation. If it is independent of the
discarded entries, it lifts to a relation on three
original units. Require the local witness to avoid those
lifts, up to three, as in the cited proof. Among at most
three triples, the expected number of zero targets is
then at most $3/2$, so we can achieve at most one.
The short equation of the cited proof at eight units
uses two units and at most one double. After fusion it
leaves six units and at least ten doubles. A triple row
there lifts by the same two successive eliminations.
If the fused parameter is retained it is absent from
the triple. If discarded, it has at least three choices,
and is discarded first when there is an excess. Conditional
on all earlier choices, use those three choices when its
coefficient is nonzero. Otherwise the preceding bound
$1/2$ applies to any dependence on free choices.
For $R$ among the at most five triples independent of
all choices, avoid up to three of their lifts. The expected
number of zero targets is at most
$\max(0,R-3)+(5-R)/2<3$, as required in
\cite[Section~8]{Piv}. These arguments use no simultaneous
merger request and the lifts are nonzero by girth.
Thus the inherited support arguments and integer tests
apply, completing the nine-unit case.

\section{Two coefficients for ten units}\label{ten}
Let $s=10$ with \eqref{largeB} in force. The optional
discarded triple is fixed at an allowed value.
Here $\rk A=9$. Write $u$ for a generator of $\ker A$
and choose column lifts $h_j$ such that $Ah_j=-B_j$.
Thus in the homogeneous solution space the unit entries are
\[
                uX+\sum_j h_j Y_j
\]
in variables $X$ and the double entries $Y_j$. For a
general target add a constant vector. Write
$W=\spn{u,h_1,\ldots,h_t}$ of dimension $r+1$.

Use the truncated ring on the $Y_j$ with $Y_j^5=0$ and put
\[
   F_l(Y)=[X^l]\prod_{i=1}^{10}
                     \left(u_iX+\sum_j(h_j)_i Y_j\right),
                          \qquad l=3,4 .
\]
Linear substitutions and directional derivatives are
well defined modulo fifth powers. In a failure neither
polynomial has a monomial with all exponents at most two
except possibly one three. Indeed a surviving such
monomial would give a top coefficient for avoiding
the ten unit exclusions. One prescribed identification at
a double suffices, since $X$ ranges over $\F_5$.
For $v\in K=\ker B$ write $\sum_j h_jv_j=\lambda u$.
Differentiating the product gives
\begin{equation}\label{der}
      \partial_v F_4=0,\qquad \partial_v F_3=4\lambda F_4.
\end{equation}

\begin{lemma}\label{fourth}
Every term of $F_4$ contains at least four factors from
coloop positions, counting with multiplicity.
If $r=5$, then $F_4=F_3=0$ in the truncated ring.
\end{lemma}
\begin{proof}
The degree is six, so the remaining patterns of positive
exponents are $(4,1,1),(4,2),(3,3)$. Fix a noncoloop $i$,
so $v_i$ need not vanish for $v\in K$. Taking a coefficient
of type $(3,1,1)$ with the three at $i$ in $\partial_v F_4$
shows there is no $(4,1,1)$ term with four at $i$.
Then at $(4,1)$ on $i,j$ we get $2v_j a_{ij}=0$,
where $a_{ij}$ is the coefficient at $Y_i^4Y_j^2$.
If $j$ is a coloop, take the coefficient at $(3,2)$
instead. It gives
\[
                4v_i a_{ij}+3v_j b_{ij}=0,
\]
with $b_{ij}$ the coefficient at $Y_i^3Y_j^3$.
Thus in either case $a_{ij}=0$.
The same last equation, exchanging indices when needed,
excludes $b_{ij}$ whenever at least one index is a
noncoloop. This proves the first assertion.

In rank five every set of two coordinates is independent
on $K$, since removing two columns leaves at least eight,
spanning the five-space by \eqref{largeB}. Thus $F_4=0$
and $F_3$ is annihilated by all derivatives along $K$.
If $F_3\ne0$ choose a nonzero term of exponent vector
$\gamma$ minimizing $E=\sum_j\max(\gamma_j-2,0)$.
We have $E\ge2$, so at most two positions have exponent
at least two, since the degree is seven. Choose a
position $i$ of exponent above two and a vector in $K$
equal to one there and zero at the other such position
of exponent at least two, if present. In the derivative
coefficient at $\gamma-\mathbf e_i$ the selected term
contributes a nonzero multiple, and every other possible
contributor has smaller $E$. This contradicts \eqref{der}.
\end{proof}

\subsection{The extension test}
Choose two distinct noncoloop columns. This is possible
since $t>r$ and every three double columns are independent.
Write $b,c$ for their lifts. Use parameters $X,Y,Z$ along
$u,b,c$ and $S=\spn{u,b,c}$. The ten unit forms on
these parameters are $u_iX+b_iY+c_iZ$, and the two
double forms are $Y,Z$. As in Section~\ref{nine}
each point has weight at most two and each line
at most six, by the support tests on fourteen positions.
In particular there are no zero forms.

For each $v\in W$ consider the product
\[
  \prod_{i=1}^{10}(u_iX+b_iY+c_iZ+v_iL)
\]
in the truncated ring in four variables. Its terms
at $X^4$ are divisible by $L^4$. Indeed write $v$
as a combination of $u$ and the lifts $h_j$ and apply
Lemma~\ref{fourth} with the two noncoloop entries
varying, and with all coloop entries multiples of $L$.
Adding a multiple of $u$ to $v$ merely translates $X$
by a multiple of $L$ and has no effect at $X^4$ in
the truncated ring. This is the reason for selecting
two noncoloops.

Use \texttt{ten.cpp} to enumerate the multisets of
ten points with the preceding incidence bounds,
keeping $Y,Z$ distinguished as an unordered pair.
As in the cubic calculation, take the first sorted
multiset under the stabilizer. There are $800$ maps
on point coordinates, given by
\[
       (d,e,f)\longmapsto(d,ae+sd,hf+td)
\]
with $a,h$ nonzero, also allowing the interchange of
$e,f$. There are $240451$ normalized multisets.
The exponents of $Y,Z$ at $X^4L^0$ must be
$(4,2),(3,3)$ or $(2,4)$. Requiring all three
coefficients to vanish leaves $3410$ multisets.

At $X^4L$ there are four linear equations in $v$.
Take their kernel modulo $S$, choosing a complement
by setting three pivot coordinates to zero. For each of the $296460$
projective points over all these complements test the terms at
$X^4L^2$ and $X^4L^3$. At most $110$ projective
points pass in any case. Since $W/S$ must fit among
them, $r\ge6$ is impossible. Indeed dimension
$r-2\ge4$ requires at least $156$ points.

Thus $r=5$. By Lemma~\ref{fourth} the coefficients at
both $X^4$ and $X^3$ vanish on $W$ in the truncated
ring. More precisely, in any parameterization along
$u$ and five vectors completing it to a basis of $W$,
the product of the ten unit forms has no term of
degree three or four in the parameter along $u$.
This follows by linear substitution from the lifts,
since translation of this parameter can affect its
cubic coefficient only through its quartic coefficient.

For the enumeration now require also vanishing at
$X^4L^4$. Within the set of passing points enumerate
all projective planes, using triples in reduced row
echelon form and checking all $31$ points for each.
Each of the $1108$ planes gives a possible $W$ by adjoining $S$.
Discard $W$ if any of the $2^{10}$ subsets of unit
coordinates has cardinality greater than twice its
rank on $W$. Indeed its relations are row equations
on the units alone, so \eqref{unitsupport} forbids
this. Exactly $328$ candidates remain. Multiplying
the ten factors on each in six variables modulo
fifth powers gives a nonzero coefficient at degree
three or four on the $u$ parameter in every case.
This is the required contradiction.

\section{Verification of the five list bounds}\label{cert}
We specify the integer inequalities for the table in
Section~\ref{smallchecks}. They use the character transform
of \cite[Section~7]{Inc}. Here the two support tests,
the minimum row supports and the exception at $S_3$
are sufficient.

For $H$ of rank $c$ write the equations as $Hy=z$,
after translating four-sets to $\F_5^\times$ and
translating and scaling three-sets to $\{0,1,-1\}$.
The scalings are absorbed into the columns. Consider
the mutually orthogonal codes
\[
     D^+=\{(\lambda H,-\lambda z)\},\qquad
     (D^+)^\perp=\{(y,u): Hy=uz\}.
\]
For either code index the words by type $(i,j,a,b,l)$.
The numbers $i,j$ count nonzeros on the first $s$ and
next $r$ positions. On the last $t$ doubled positions
$a,b$ count letters in $\{\pm1\},\{\pm2\}$ respectively.
Normalize the extra final letter to $l=1$ if nonzero,
by common scaling. At $l=0$ scale to give $a\ge b$.
A type includes all the scalar multiples, counted as
distinct words for a nonzero word.

For any word $x$ of type $C$ let
\[
     N_{R,C}=\sum_{y\text{ of type }R}
                       \exp(2\pi\mathrm i\, x\cdot y/5),
\]
summing over the whole ambient space with the indicated
type. This depends only on $R,C$ by the permutations,
scalings in the first two blocks, sign changes and
common scaling preserving the types. The four nonzero
dot-product counts agree. Thus these are integer sums.
In \texttt{check.py} we compute them by two ordinary
Krawtchouk factors and a convolution counting letters
and dot products modulo five.

If $Y$ counts types in $D^+$, character orthogonality
gives $NY$ equal to $5^c$ times the type counts in
$(D^+)^\perp$. In particular with $G$ the sum of the
rows of $N$ with $i=s,j=r,b=0,l=1$, we have $GY$
equal to $4\cdot5^c$ times the solution count. For
source types other than zero require $i+j+a+b\ge g$
unless $s=i=3$. The zero columns of the row word,
excluding the final letter, lie in rank at most $c-1$.
Reject a source type if the lightest $c$ such columns
weigh less than eight or the lightest $c+1$ weigh
less than twelve, when present.

Use each file's positive scale $M$ and multipliers
$\alpha$. A negative multiplier is allowed only if
\[
                   l=0,\qquad 0<i+2(j+a+b)<8,
\]
which forces a zero entry in $NY$. Put $R=MG-\alpha N$.
Since the origin occurs once, this gives
\[
               M GY\ge R_0+(5^c-1)\min_{C\ne0} R_C,
\]
using the permitted source types. Here are the exact
right sides.
\begin{center}
\begin{tabular}{llrr}
\toprule
Test&File&$M$&Numerator\\
\midrule
$D$&\texttt{double.json}&$10^{13}$&973809070011859320\\
$T$&\texttt{two.json}&$10^{13}$&1197191327032673180\\
$S_1$&\texttt{one6.json}&$10^{14}$&6576029841923414941040\\
$S_2$&\texttt{two6.json}&$10^{14}$&1692740821144793699920\\
$S_3$&\texttt{three6.json}&$10^{14}$&720235363909057231540\\
\bottomrule
\end{tabular}
\end{center}
Dividing by $4\cdot5^c M$ and taking ceilings proves
the stated bounds. The numerical optimization used
to find the multipliers is unnecessary for this proof.

The Lean calculation uses the quadratic integer method of
\cite[Section~7.1]{Inc}. With $\tau=2\cos(2\pi/5)$,
$\tau'=-1-\tau$ and $\tau^2=1-\tau$, use the polynomial
\[
 (1+2X+2Y)^{t-a-b}
 (1+\tau X+\tau'Y)^a(1+\tau'X+\tau Y)^b .
\]
For coefficient $u+v\tau$ at output counts $p,q$,
the circular factor at final letter zero is $2u-v$,
halved for $p=q$. At final letter one it is $4u-2v$
or $3v-u$ according as the source final letter is
zero or one. For the packed computation take $X=B=2^{160}$
and $Y=B^{t+1}$, reversing the exponent $p+(t+1)q$
on the multiplier side about $t(t+2)$. This exponent
is injective on the pairs. As in the cited proof, the
central digit gives twice the desired result with
doubled factors. By the two real embeddings and the
ordinary character sums every signed coefficient of
the product has absolute value at most
\[
 8\cdot5^{s+r+t}\left(M(t+1)+\sum|\alpha|\right)
       <8\cdot5^{15}\cdot2^{60}<2^{100},
\]
where the multiplier bound follows by addition in
the five files. The lower digits therefore contribute
less than one half after dividing by the central power.
One rounds, takes the centered residue modulo $B$ and
divides by two. The ancillary Lean proof checks this
integer calculation and the inequalities on the five
numerators.

\section{Conclusion and verification}
\begin{proof}[Proof of Theorem~\ref{matrix}]
By \cite{Inc}, any first homogeneous failure through the
claimed range has order twenty-five. Use the projection
\eqref{WP}. Lemma~\ref{small}, Proposition~\ref{threeq}
and Proposition~\ref{q6} together with the profile table
leave $q=4,5$. After the earlier checks only the cases of
six and nine checks remain. Proposition~\ref{sixchecks}
and Sections~\ref{nine} and~\ref{ten} give a contradiction
in each case. Thus the homogeneous result holds.

For the affine assertion use the rank-one change of
\cite{RSI}. Put $t=A\alpha-\beta$ and choose $c\ne0$
such that $B=A+ct e_1^{\mathsf T}$ is invertible.
The determinant is affine in $c$ and nonzero at zero.
Given a homogeneous witness $y$ for $B$, put
$x=\alpha+y/(cy_1)$. Both $x-\alpha$ and
$Ax-\beta=By/(cy_1)$ are nowhere zero.
\end{proof}

The ancillary files include all new finite searches and
the integer multipliers. The earlier results used in the
reductions have their own checks linked from the references.
The matrix tests in \texttt{matrix.py} exercise the
transfer on actual inputs. The proof for all inputs is
the argument above.

The Lean~4 files verify the five numerical bounds and
the resulting strict inequalities. They also check the
triangle calculation over a commutative ring of characteristic
five, several coefficient equations and the minimal-excess
argument for a coefficient table annihilated along directions
projecting onto every pair. The general affine equivalence
and a character-sum implication were formalized separately
in \cite{Piv,Inc}. The derivation of the coefficient equations,
the geometry, the searches and the connection of the packed
integers with the character transform remain written arguments
or separate computations. There is no claim of an end-to-end
formal proof at five. The unrestricted problem over $\F_5$
remains open here.

\section*{Contributions}
Nazeeh Abdul-Hadi directed this investigation, specified the
starting reductions at dimension fifteen and required
independent checks and formal verification. OpenAI Codex
developed the proofs, code and manuscript. Separate Codex
sessions reviewed the arguments and repeated calculations
within the project.

\end{document}